\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,microtype,tikz}
\usepackage[title]{appendix}
\usepackage{placeins}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfauthor={Peter Graham},
pdftitle={A fixed switching distance can miss almost all first contacts in three-body Newtonian scattering}]{hyperref}
\newcommand{\R}{\mathbb R}
\newcommand{\cL}{\mathcal L}
\newcommand{\cK}{\mathcal K}

\newcommand{\Prob}{\mathbf P}
\newcommand{\vol}{\operatorname{vol}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{A fixed switching distance can miss almost all first contacts in three-body Newtonian scattering}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{January 4, 2027}
\begin{document}
\maketitle
\begin{abstract}
We prove that a fixed switching distance, beyond which a binary is treated as isolated once
the third body has left, can miss almost all first contacts as the contact distance $\rho$ tends to zero.
The rule idealizes those in the scattering codes of McMillan and Hut and of Fregeau, Cheung,
Portegies Zwart and Rasio. For arbitrary fixed positive masses in three-dimensional Newtonian gravity
we construct a smooth incoming population, launched from a fixed sphere, on which a contact has probability
of order $\rho^{5/6}$. The probability that a contact occurs and is missed by a switch at distance $L$,
at least the launch radius, is of order $\sqrt\rho\,\max(L,\rho^{-1/6})^{-2}$.
These upper bounds hold for every bounded density of first entries
through a sufficiently large launch sphere, with energies in a fixed negative band and bounded
launch speed. For such densities, contact before the last exit from the sphere has probability
$O(\rho^{11/12})$. The key step shows that a first contact far from the third body must graze the
contact sphere. All numbered statements are checked in Lean.

This work has not yet been reviewed by experts. The proofs, Lean formalization, reviews
and text were produced by AI models from OpenAI, Anthropic and Google, working under
the author's direction.
\end{abstract}

\section{Introduction}
When a single star scatters off a binary, a collision need not happen while the
three bodies are close together. The departing star still exerts a tide on the
binary it leaves behind, and a very eccentric binary needs only a small change of
angular momentum to bring its two members into contact. Codes that integrate such
encounters stop following the full motion once the tide of the departing body falls
below a threshold, and then treat the binary as isolated. Such rules are described by McMillan and Hut \cite{MH} and by
Fregeau, Cheung, Portegies Zwart and Rasio \cite{FCZR}. The latter expect the threshold to matter little for the statistics of outcomes. We ask how
many contacts a rule of this kind can lose, in the idealized case in which the
motion is exact and the last departure is known.

Let $P(\rho)$ be the probability that some pair ever comes within $\rho$. On the population we construct, $P(\rho)$ is of order $\rho^{5/6}$. A switch at a
distance $L$ at least the launch radius misses a contact with probability of order $\sqrt\rho\,\max(L,\rho^{-1/6})^{-2}$, so for fixed $L$ it loses almost all contacts
as $\rho$ tends to zero. Typical first contacts happen when the third body is at distance of order $\rho^{-1/6}$, and the switching distance must grow at least at this rate to capture a positive fraction. Contacts before the third body last leaves the launch sphere have probability only $O(\rho^{11/12})$. All numbered statements are checked in Lean (Section~\ref{sec:formal}).
\paragraph{Prior work.}
Cross sections for close approaches in binary--single encounters have been computed since Hut and Inagaki \cite{HI}, who start from
circular binaries and find a power near $0.4$ of the distance, turning linear at very small distances. G\"ultekin, Miller and Hamilton
\cite{GMH}, also for circular binaries, fit two power laws, with exponents $0.85$ and $0.35$. They find in separate local fits that the exponent approaches one only below $10^{-5}$ of the initial separation, and say that the scaling is not completely understood.
Samsing, MacLeod and Ramirez-Ruiz \cite{SMR} model collisions during close interactions and obtain a cross section linear in the contact distance.
Our lower bound needs a population with positive density on very eccentric binaries, and we count over the whole future, including the infinite receding leg. So the power $5/6$ does not contradict these results.

We know of no earlier analysis of the contacts lost after a switch.

The distance scale $\rho^{-1/6}$, at which the tide of one orbit changes the angular momentum by the amount that separates a near miss from a collision, appears in Katz and Dong \cite{KD} for a close pair orbited by a distant bound third body. The eccentricity changes caused by distant flybys were computed by Heggie and Rasio \cite{HR}.
Closest in method is D'Ambrosio \cite{DA}, who proves laws for late returns at equal masses and bounds the flux of nearly radial
binaries through a surface far out in phase space, on an excursion from which the third body returns. A first contact can occur between two crossings of such surfaces, or on a leg that never returns,
and we do not derive our counts from that bound. That the initial states leading to a collision have measure zero is due to Saari \cite{Sa,Sb}. This says nothing about close approaches at arbitrarily late times. Here the bound on $P(\rho)$ controls them, and it implies that almost every trajectory exists for all later times.

\section{Setting and results}\label{sec:setting}
Fix masses $m_1,m_2,m_3>0$, the constant $G>0$ and units of length and time.
Put $M=m_1+m_2+m_3$. Point masses move in $\R^3$ under Newtonian gravity in the
center-of-mass frame, so the collision-free phase space is an open set in $\R^{12}$.
Let $H$ be the total energy and $J$ the total angular momentum. Fix
$0<H_0<H_1$ and consider energies
\begin{equation}\label{band}
 -H_1\le H\le -H_0 .
\end{equation}
For a chosen pair, which we label $1,2$, let $x$ be the displacement of body $1$ from
body $2$ and let $y$ be the displacement of body $3$ from the center of mass of the pair. Write
\[
 s=|x|,\quad Y=|y|,\quad v=\dot x,\quad U=\dot y .
\]
Since the potential energy is at most $-H_0$, some pair is at distance at most $C_0/2$,
where $C_0=2H_0^{-1}\sum_{i<j}Gm_im_j$. For $L\ge 4C_0$ call
$\{s<C_0,\ Y>L\}$ the \emph{channel} of the pair at radius $L$. In a channel the distances to the
third body are at least $Y-s>3C_0$, so $s\le C_0/2$ and the three channels are disjoint.

\paragraph{Launch.} Fix $R\ge4C_0$. Choose the labels so that the incoming body is body $3$. The masses are arbitrary, so this is no restriction.
Let $\Sigma$ be the set of states with $s<C_0$, $Y=R$ and $\dot Y<0$. Its \emph{flux} is the measure $\Phi$
given by $|\dot Y|$ times surface measure in phase space, that is
\[
 d\Phi=R^2|n\cdot U|\,d^3x\,d^3v\,d\Omega_n\,d^3U,\qquad y=Rn ,
\]
where $d\Omega_n$ is surface measure on the unit sphere.
Let $\cL\subset\Sigma$ be the set of \emph{first entries}. These are the
states whose backward motion exists for all $t<0$ and stays in the channel at radius $R$.
A launch \emph{comes from infinity} if moreover $Y\to\infty$ and $U$ tends to a nonzero limit as $t\to-\infty$.
For constants $\kappa,u_0\ge0$ an \emph{admissible law} $\Prob$ is a
probability measure on $\cL$ with a density at most $\kappa$ with respect to $\Phi$, carried by launches that satisfy
\eqref{band} and $|U|\le u_0$. If the incoming body is random, the law is a convex combination of three such laws, and the upper bounds below apply to each of them.

\paragraph{Contacts and switching.} Follow the exact motion from launch on its maximal
interval $[0,T)$. A \emph{contact} occurs at a time when some pair is at distance at most $\rho$. All
pairs share the same contact distance. Let $P=P(\rho)$ be the probability of
a contact at some time in $[0,T)$. At a first contact let $Z$ be the value of $Y$
in the labeling of a contacting pair.

For $L\ge R$ let $\tau_L$ be the last time at which the trajectory is outside all channels at radius $L$. It is the last time at which
the trajectory crosses $Y=L$ outward into a channel. Theorem~\ref{thm:upper} shows that $T=\infty$ and that $\tau_L$ exists for all $L\ge R$, almost surely. Let
$P_{\rm pre}$ be the probability of a contact in $[0,\tau_R]$. The \emph{switching procedure}
reports a contact if one occurs in $[0,\tau_L]$, or if the pair whose channel the trajectory enters at $\tau_L$, evolved from its
state at $\tau_L$ as an isolated Kepler binary, comes within $\rho$.
Let $M(L)$ be the probability that a contact occurs and the
procedure does not report it. It is not conditioned on contact.
These events are measurable up to null sets, as we note in Appendix~\ref{app:exit}.

Throughout, put
\[
 N=\rho^{-1/6},\qquad m(Y)=\min\bigl(\rho,\sqrt\rho\,Y^{-3}\bigr).
\]
We write $f\lesssim g$ if $f\le Cg$ with $C$ independent
of $\rho$, $L$, the trajectory and the other free variables of the inequality, and $f\asymp g$ if both $f\lesssim g$ and $g\lesssim f$.

\begin{theorem}[Upper bounds]\label{thm:upper}
There is $R_0\ge4C_0$, depending on the masses, $H_0$ and $H_1$, such that the following holds
for every $R\ge R_0$ and all $\kappa,u_0\ge0$. There are constants $A>R$, $C$ and
$\rho_0>0$, depending on the masses, $H_0,H_1,R,\kappa$ and $u_0$, such that for every admissible law
the motion is almost surely complete with a last exit $\tau_L$ for every $L\ge R$, the events below are measurable up to null sets, and for
$0<\rho\le\rho_0$ and all $L\ge R$
\[
 P\le C\rho^{5/6},\qquad P_{\rm pre}\le C\rho^{11/12},\qquad
 M(L)\le C\sqrt\rho\,\max(L,\rho^{-1/6})^{-2}.
\]
Moreover, whenever $A\le\alpha\le\beta\le2\alpha$,
\begin{align}
 \Prob(\text{a first contact occurs at a time }t>0\text{ with } Z\in[\alpha,\beta])&\le C(\beta-\alpha)\,m(\alpha),\label{dens}\\
 \Prob(\text{the same, and } t\le\tau_R)&\le C(\beta-\alpha)\,\alpha^{-1/2}m(\alpha) .\label{denspre}
\end{align}
\end{theorem}

\begin{theorem}[A matching population]\label{thm:lower}
For every choice of positive masses there are $H_0,H_1$, $R\ge4C_0$ and a compact set $\cK\subset\cL$ of launches that come from infinity, with the following properties.
\begin{enumerate}
\item[(i)] There is an admissible law, for some $\kappa$ and $u_0$, whose density with respect to $\Phi$ is a smooth compactly supported function of the launch state and is
bounded below by a positive constant on $\cK$. It is carried by launches that come from infinity.
\item[(ii)] Let $\kappa,u_0\ge0$ and $\eta>0$. There are constants $A\ge R$ and $c,C,\rho_0>0$ such that for every admissible law with density at least $\eta$ on $\cK$, and for
$0<\rho\le\rho_0$ and all $L\ge R$,
\[
 P\ge c\rho^{5/6},\qquad M(L)\ge c\sqrt\rho\,\max(L,\rho^{-1/6})^{-2},
\]
the probability in \eqref{dens} is at least $c(\beta-\alpha)m(\alpha)$ whenever $A\le\alpha<\beta\le2\alpha$,
and the upper bounds for $P$, $P_{\rm pre}$, $M(L)$ and \eqref{dens} in Theorem~\ref{thm:upper} hold with this $C$. Moreover
\begin{equation}\label{captured}
 0\le P-M(L)\le C(\rho^{11/12}+\rho L).
\end{equation}
\end{enumerate}
\end{theorem}
The set $\cK$, the constants and the law in (i) do not depend on $\rho$ or $L$.

\begin{corollary}\label{cor:miss}
For every law as in Theorem~\ref{thm:lower}(ii), uniformly in $L\ge R$ and $0<\rho\le\rho_0$,
\[
 \frac{M(L)}{P}\asymp\min\bigl(1,(\rho^{-1/6}/L)^2\bigr),\qquad
 1-\frac{M(L)}{P}\lesssim \rho^{1/12}+L\rho^{1/6}.
\]
In particular $M(L)/P\to1$ as $\rho\to0$ for every fixed $L\ge R$, and also for $L=L(\rho)\ge R$ with $L=o(\rho^{-1/6})$.
\end{corollary}
Thus, for small $\varepsilon>0$, missing at most a fraction $\varepsilon$ of the contacts requires
$L\ge c\,\rho^{-1/6}\varepsilon^{-1/2}$, and $L\ge C\rho^{-1/6}\varepsilon^{-1/2}$ suffices, with $c,C$ depending on
the population. Figure~\ref{fig} shows the reason.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1.7cm,y=0.62cm]
 \fill[blue!12] (1,-5) -- (1,-3) -- (2,-2) -- (3.5,-5) -- cycle;
 \draw[->] (0,-5) -- (4.3,-5) node[below left] {distance $Y$};
 \draw[->] (0,-5) -- (0,-0.6) node[left] {$m(Y)\,Y$};
 \draw[very thick,blue] (0,-4) -- (2,-2) -- (3.5,-5);
 \draw[dashed] (1,-5) -- (1,-0.9) node[right] {switch};
 \draw[dotted] (2,-5) -- (2,-2);
 \node[below] at (2,-5) {$\rho^{-1/6}$};
 \node[below] at (1,-5) {$L$};
 \node[above left] at (0.9,-3.1) {$\rho Y$};
 \node[right] at (2.75,-3.3) {$\sqrt\rho\,Y^{-2}$};
\end{tikzpicture}
\caption{Order of magnitude of the first-contact probability per unit of $\log Y$, where $Y$ is
the distance of the third body at contact. Both axes are logarithmic. The peak, of height $\rho^{5/6}$, moves outward as $\rho\to0$. A fixed $L$
captures only contacts to its left, up to smaller terms. The shaded contacts are missed.}\label{fig}
\end{figure}

\paragraph{Idea of the proof.} A trajectory can revisit a distant sphere many times, so we count first contacts on the contact surface itself. The pair's angular momentum $h=x\times v$ is
of order $\sqrt\rho$ at contact. The cost of this in phase volume is $O(\rho)$ for each unit of $Y$,
which gives the first term of $m$. When the third body is at distance $Y$, its tide changes
$|h|^2$ by only $O(\sqrt\rho\,Y^{-3})$ during one orbit of the pair. If the pair
crossed the contact sphere more steeply than this change allows, it would already have crossed
it one orbit earlier. This gives the second term. Contacts
on returning excursions happen while the third body has radial speed $|\dot Y|=O(Y^{-1/2})$, which accounts for the smaller power $\rho^{11/12}$.
For the lower bounds we choose binaries oriented so that the tide decreases $|h|$ steadily while the third
body recedes. Running the motion backward from contacts at all distances, we show that these are first contacts with launches in a single compact set.
All counts use one exact identity, Lemma~\ref{lem:tube}, applied to thin layers of states just before contact.

\section{Exterior motion, flux and grazing}\label{sec:prelim}
\subsection{Equations in a channel}
Put $\mu=G(m_1+m_2)$, $\gamma=m_2/(m_1+m_2)$, $\sigma=1-\gamma$, $k(z)=z/|z|^3$, and let
$a=m_1m_2/(m_1+m_2)$ and $b=m_3(m_1+m_2)/M$ be the reduced masses. Put
\[
 E=\tfrac12|v|^2-\mu/s,\quad h=x\times v,\quad D=x\cdot v,\quad
 W=\frac{Gm_1m_3}{|y-\gamma x|}+\frac{Gm_2m_3}{|y+\sigma x|}.
\]
Then
\begin{equation}\label{HJ}
 H=aE+\tfrac b2|U|^2-W,\qquad J=ah+b\,y\times U,
\end{equation}
\[
 \dot v=-\mu x/s^3+F,\qquad F=Gm_3\bigl(k(y-\gamma x)-k(y+\sigma x)\bigr),
\]
\begin{equation}\label{deriv}
 \dot h=x\times F,\quad \dot E=v\cdot F,\quad \dot D=2E+\mu/s+x\cdot F,\quad (s^2)'=2D.
\end{equation}
Also $\dot U=-GM\bigl(\sigma k(y-\gamma x)+\gamma k(y+\sigma x)\bigr)$.
Whenever $s\le Y/4$, both distances to the third body are at least $3Y/4$. Taylor expansion,
in which the first-order terms of $\dot U$ cancel, gives
\begin{equation}\label{force}
 |F|\lesssim sY^{-3},\qquad \dot U=-GMy/Y^3+O(s^2Y^{-4}),\qquad |\dot U|\lesssim Y^{-2},\qquad W\lesssim Y^{-1}.
\end{equation}
Let $U_\perp$ be the part of $U$ perpendicular to $y$. Choose $R_0\ge4C_0$ so large that $W\le H_0/2$ for
$Y\ge R_0$ in a channel. At a launch under an admissible law $E<0$, so $|h|^2\le2\mu s$ is bounded, and $|y\times U|\le Ru_0$.
Hence $|J|$ is bounded, and it is conserved. By \eqref{HJ}, along every launched trajectory,
\begin{equation}\label{ext}
 -E\asymp1+|U|^2,\quad s\lesssim(1+|U|)^{-2},\quad |v|\lesssim s^{-1/2},\quad |h|\le\sqrt{2\mu s},\quad
 |U_\perp|\lesssim Y^{-1}
\end{equation}
at all times in a channel at radius $R_0$. The second and third bounds use $|v|^2=2E+2\mu/s\ge0$ with $E<0$, and the last one uses $|y\times U|\le(|J|+a|h|)/b$.

Let $v_\perp$ be the part of $v$ perpendicular to $x$. Put $v_r=\dot s$ and
\begin{equation}\label{Q}
 Q=|h|^2-2\mu\rho-2E\rho^2 .
\end{equation}
Since $D^2=s^2|v|^2-|h|^2=2Es^2+2\mu s-|h|^2$, we have $Q=-D^2=-\rho^2v_r^2$ when $s=\rho$.

\begin{lemma}\label{lem:kepler}
Suppose that an isolated Kepler binary starts at distance $s>\rho$ and comes within $\rho$. Then $Q\le0$.
\end{lemma}
\begin{proof}
For the isolated binary $E$ and $h$, and hence $Q$, are constant. By continuity $s=\rho$ at some time, and there $Q=-D^2\le0$.
\end{proof}

\subsection{Transport}
For $z\in\cL$ let $\Psi(z,t)$ be the state at time $t$ of the trajectory launched at $z$. For a Borel set $B_0\subset\cL$ let
$\mathcal W(B_0)$ be the set of $(z,t)$ with $z\in B_0$ and $t>0$ such that the trajectory exists on $[0,t]$ and has no contact there. In the next lemma $|\cdot|$ of a set of times is its length, and $\vol$ is Lebesgue measure in $(x,v,y,U)$.

\begin{lemma}\label{lem:tube}
For $\rho>0$, every Borel set $B_0\subset\cL$ and every Borel set $B$ of states,
\[
 \int_{B_0}\bigl|\{t:(z,t)\in\mathcal W(B_0),\ \Psi(z,t)\in B\}\bigr|\,d\Phi(z)=\vol\bigl(B\cap\Psi(\mathcal W(B_0))\bigr).
\]
\end{lemma}
In particular, under an admissible law the expected time before contact that is spent in $B$ is at most $\kappa\vol(B)$. The proof, in Appendix~\ref{app:transport}, uses only Liouville's theorem and the fact that a launch is a
\emph{first} entry, which makes $\Psi$ injective.

\subsection{Counting contacts and switches}
\begin{lemma}\label{lem:contact}
For every $K>0$ there is $C$, depending on $K$, the masses, $H_0$ and $H_1$, such that the following holds. Let $\Prob$ be an admissible law, let $0<\rho\le1$, $0\le\alpha\le\beta$ and
$e,\lambda\ge0$, and fix a pair. The probability of a first contact at a time $t>0$, made by this pair, with
\begin{equation}\label{box}
 \alpha\le Y\le\beta,\quad D^2\le e,\quad(1+|U|)\,|y\times U|\le K,\quad|y\cdot U|\le\lambda Y
\end{equation}
in the labeling of the pair, is at most $C\kappa(\beta-\alpha)\min(\lambda,1)\,e$.
\end{lemma}
\begin{lemma}\label{lem:switch}
For every $K>0$ there is $C$ as in Lemma~\ref{lem:contact} with the following property. Let $\Prob$ be an admissible law, let $\rho>0$, $L\ge\max(1,4C_0)$ and $0\le e\le1$, and fix a pair.
The probability that, at some time $t>0$ up to which there is no contact, $Y=L$, $s\le C_0$, $|h|^2\le e$ and $|y\times U|\le K$ in the labeling of this pair
is at most $C\kappa e$, uniformly in $L$.
\end{lemma}
\begin{lemma}\label{lem:launch}
There is $C$, depending on the masses, $H_0,H_1,R,\kappa$ and $u_0$, such that $\Prob(s(0)\le r)\le Cr^{3/2}$ for every admissible law and every $r>0$.
\end{lemma}
The proofs are in Appendix~\ref{app:layers}. To see the order in Lemma~\ref{lem:contact}, note that the flux through $s=\rho$ is $\rho^2|v_r|$ times volume in the other variables. For fixed $x,y,U$
the energy confines $|v_\perp|^2$ to an interval of bounded length, and
\begin{equation}\label{cancel}
 \rho^2\int_{\rho^2v_r^2\le e}|v_r|\,dv_r=e .
\end{equation}

\subsection{Constraints at a first contact}
\begin{lemma}\label{lem:fast}
Let $R$, $u_0$ and the energy band be fixed. There is a constant $K$ such that for $0<\rho\le1$, at every first contact at a time $t>0$ of a trajectory launched in $\cL$ with \eqref{band} and $|U|\le u_0$, in the labeling of every contacting pair,
\[
 (1+|U|)\,|y\times U|\le K,\qquad D^2\le K\rho .
\]
\end{lemma}
If the product were large, the third body would have been equally fast at launch. Appendix~\ref{app:fast} gives the proof.

\begin{lemma}\label{lem:graze}
In the situation of Lemma~\ref{lem:fast} there are constants $K$ and $A_0$ such that $D^2\le K\sqrt\rho\,Y^{-3}$ at every such first contact with $Y\ge A_0$.
\end{lemma}
\begin{proof}
Let $t_*$ be the time of the first contact, $Y_*=Y(t_*)$ and $p=1+|U(t_*)|$, and take $A_0>2R$. At contact $D^2=-Q$. We show that
\[
 -Q(t_*)\lesssim\sqrt\rho\,p^{-7}Y_*^{-3},
\]
which is slightly more than we need. For $A_0$ large, $s(t_*)=\rho\le1\le Y_*/4$ gives $W\le H_0/2$ at $t_*$. Then $aE\le-H_0/2$ by \eqref{band}, so $s(t_*)\le2Gm_1m_2/H_0<C_0$. As $Y_*>R$, the state at $t_*$
lies in the channel of the contacting pair. Consider the preceding interval $[t_*-\theta,t_*]$ with $\theta=K_0p^{-3}$, where $K_0$ is a large constant to be chosen. While $Y\ge Y_*/2$, \eqref{force} shows that $|U|$
changes by $O(K_0Y_*^{-2})$ and $Y$ by at most $2K_0$. For $A_0$ large in terms of $K_0$, it follows that on the whole interval
\[
 Y\ge\tfrac34Y_*>\tfrac32R,\qquad 1+|U|\asymp p,\qquad s\lesssim p^{-2},
\]
with implied constants independent of $K_0$. The interval therefore lies in the channel. It also lies after launch, since $Y(0)\le R+C_0\le\frac54R$ in the labeling of every pair, and there is no collision before $t_*$.
In particular $\rho\lesssim p^{-2}$. Before $t_*$ we have $s>\rho$.

\emph{Variation of $Q$.} By \eqref{deriv}, $\dot Q=2h\cdot(x\times F)-2\rho^2v\cdot F$. Where $Q\le0$, we have $|h|^2\le2\mu\rho$ because $E<0$. There
\begin{equation}\label{Qdot}
 |\dot Q|\lesssim(\sqrt\rho\,s^2+\rho^2\sqrt s)Y_*^{-3}\lesssim\sqrt\rho\,p^{-4}Y_*^{-3},
\end{equation}
where the second step uses $\rho\le s$. Put $d=\sqrt\rho\,p^{-7}Y_*^{-3}$ and let $C_1$ be the constant in \eqref{Qdot}. If
$Q(t_*)<-(C_1K_0+C_2)d$, then $Q<-C_2d$ on the whole interval, since going backward $Q$ cannot reach $-C_2d$ within time $\theta$.
We show that this is impossible for suitable constants $C_2$ and $K_0$.

\emph{Comparison.} On $[t_*-\theta,t_*)$ put $f=s^2-\rho^2>0$ and $u=D/f$. From \eqref{Q}, $Q=2Ef+2\mu(s-\rho)-D^2$. Since $f'=2D$, \eqref{deriv} gives the identity
\begin{equation}\label{riccati}
 u'+u^2=\frac{\dot Df-D^2}{f^2}=\frac{Q+(x\cdot F)f-\mu(s-\rho)^2/s}{f^2}.
\end{equation}
If $s\ge2\rho$, then $|(x\cdot F)f|\lesssim s^4Y_*^{-3}$. This is at most $\mu(s-\rho)^2/(2s)$ for $A_0$ large, because
$s$ is bounded and $(s-\rho)^2/s\ge s/4$. If $\rho<s<2\rho$, then $|(x\cdot F)f|\lesssim\rho^4Y_*^{-3}\lesssim d$, since
$\rho^{7/2}\lesssim p^{-7}$. Choose $C_2$ larger than the last implied constant. In both cases
\[
 u'+u^2\le-\frac{\mu(s-\rho)^2}{2sf^2}=-\frac{\mu}{2s(s+\rho)^2}\le-\nu^2,\qquad \nu=cp^3,
\]
with $c>0$ independent of $K_0$, because $s(s+\rho)^2\le4s^3\lesssim p^{-6}$. Hence $(\arctan(u/\nu))'\le-\nu$. Since
$\arctan$ has range of length $\pi$, a closed interval on which this holds has length at most $\pi/\nu$. Applying
this to closed subintervals of $[t_*-\theta,t_*)$ gives $K_0p^{-3}\le\pi/(cp^3)$, which fails if $K_0>\pi/c$.
Fix such a $K_0$ and then $A_0$.
\end{proof}

\subsection{Last exits and returning legs}
\begin{lemma}\label{lem:exit}
In \textup{(ii)} and \textup{(iii)} a bound on $|J|$ and the energy band are fixed.
\begin{enumerate}
\item[(i)] Let $\Prob$ be an admissible law and $\rho>0$. Almost every launch has a contact, or has a motion that exists for all $t\ge0$ with a last exit $\tau_L$ for every $L\ge R$.
\item[(ii)] There is $A_0$ such that for every $L\ge A_0$ and every motion on $[0,\infty)$ with a last exit $\tau_L$, the trajectory stays in one channel at radius $L$ after $\tau_L$, and there $Y$ increases strictly to infinity from $\tau_L$ on.
\item[(iii)] There are $K$ and $A_0$ such that for every $L\ge A_0$ and every motion on $[0,t_1]$ that is outside the channels at radius $L$ at both ends, $|y\cdot U|\le K\sqrt Y$
at every time at which it is in such a channel, in the labeling of its pair.
\end{enumerate}
\end{lemma}
The proof is in Appendix~\ref{app:exit}.

\section{Proof of Theorem~\ref{thm:upper}}\label{sec:upper}
Let $R_0$ be large enough for \eqref{ext} and all lemmas above. Take $R\ge R_0$, an admissible law, and $A>R$ larger than $4C_0$ and the constants $A_0$ in Lemmas~\ref{lem:graze} and \ref{lem:exit}.

\paragraph{First contacts.} By Lemma~\ref{lem:launch}, $\Prob(s(0)\le\rho)\lesssim\rho^{3/2}$, and the other pairs are not in contact at launch. Other first contacts occur at times $t>0$. There
Lemmas~\ref{lem:fast} and \ref{lem:graze} give \eqref{box} with $e\lesssim\rho$, and with $e\lesssim m(\alpha)$ if $\alpha\ge A$. Letting $\lambda\to\infty$ in Lemma~\ref{lem:contact} removes the last condition in \eqref{box}. Summing over the three pairs gives \eqref{dens}, and
\begin{equation}\label{near}
 \Prob(\text{first contact at a time }t>0,\ Z\le\beta)\lesssim\rho\beta .
\end{equation}
For small $\rho$ we have $N\ge A$. Summing \eqref{dens} over the intervals $[2^j\ell,2^{j+1}\ell]$, $j\ge0$, gives
\begin{equation}\label{tail}
 \Prob(\text{first contact at a time }t>0,\ Z\ge\ell)\lesssim\sqrt\rho\,\ell^{-2}\qquad(\ell\ge N).
\end{equation}
With $\beta=\ell=N$ we obtain $P\lesssim\rho^{3/2}+\rho N+\sqrt\rho\,N^{-2}\lesssim\rho^{5/6}$.

\paragraph{Completeness.} Apply Lemma~\ref{lem:exit}(i) for $\rho\to0$. Since $P(\rho)\to0$, almost surely the motion exists for all $t\ge0$ and has a last exit $\tau_L$ for every $L\ge R$.

\paragraph{Contacts before the last exit.} Since $A>R$, we have $\tau_R\le\tau_A$. Consider a first contact at a time in $(0,\tau_A]$ with $Z>A$. At launch and at $\tau_A$ the trajectory is outside the channels at radius $A$.
So Lemma~\ref{lem:exit}(iii) gives $|y\cdot U|\lesssim\sqrt Y$, and \eqref{box} holds on $[\alpha,\beta]$ with $\lambda\lesssim\alpha^{-1/2}$. This proves \eqref{denspre}, also with $\tau_A$ in place of $\tau_R$. Summing over dyadic intervals below $N$, and using \eqref{near} up to $A$ and \eqref{denspre} with $\tau_A$ in place of $\tau_R$ beyond $N$,
\begin{equation}\label{pre}
 \Prob(\text{contact in }[0,\tau_A])\lesssim\rho^{3/2}+\rho+\rho N^{1/2}+\sqrt\rho\,N^{-5/2}\lesssim\rho^{11/12}.
\end{equation}

\paragraph{Missed contacts.} A missed contact occurs after $\tau_L$, so it has $Z>L$. If $L\ge N$, then \eqref{tail} gives $M(L)\lesssim\sqrt\rho\,L^{-2}$. If $L<N$, then
$M(L)\le P\lesssim\rho^{5/6}=\sqrt\rho\,N^{-2}$. \qed

\section{Proof of Theorem~\ref{thm:lower}}\label{sec:lower}
\subsection{States at contact}
We prescribe states at contact and follow them backward. Use the channel of bodies $1,2$, let $e_1,e_2,e_3$ be an orthonormal right-handed frame, and put $g=(e_2+e_3)/\sqrt2$.
The third body passes at a distance of order $B$, close to the plane of $e_1$ and $e_3$, and leaves in a direction near $e_3$. The long axis of the binary is near the line of $g$, at $45^\circ$ to $e_3$. The tide of the departing body then adds to $h$ a multiple of $e_1$. Since $h$ points near $-e_1$ at contact, $|h|$ decreases until then.
Fix a short open interval of values $E_*<0$ and one of values $V>0$, and a band \eqref{band} whose interior contains all values $aE_*+bV^2/2$ for these intervals. Fix constants in the order $K$, $\xi$, $\theta$ and $\delta$, $B$, $R\ge4KB$, $\rho_0$, each depending on
the earlier ones and the masses. Here $K$, $B$ and $R$ are sufficiently large, and the tolerances $\xi$, $\theta$, $\delta$ and the bound $\rho_0$ are sufficiently small. In particular $\delta<4\mu$. Constants in $\lesssim$, and the constants $c,c_i,C,C_i$ below, depend only on the masses and the two
intervals unless stated otherwise.

Put $A_1=2R+1$. For $0<\rho\le\rho_0$ let $\mathcal F_\rho$ be the set of states with $s=\rho$, $D<0$ and $Y_*>A_1$ such that, with $n_*=y/Y_*$, $\omega_*=x/\rho$, $V=n_*\cdot U$ and $\ell=-Y_*U_\perp/V$, the values of $E$ and $V$ lie in the chosen intervals and
\begin{equation}\label{family}
\begin{gathered}
 U=V(n_*-\ell/Y_*),\quad\ell\perp n_*,\quad |V\ell-VBe_1|<\theta B,\quad \tfrac\delta2m(Y_*)<-Q<\delta m(Y_*),\\
 |n_*-e_3|<\theta,\quad|\omega_*-g|<\theta,\quad|\hat h+e_1|<\theta,\quad\hat h=h/|h|.
\end{gathered}
\end{equation}
Stars denote values at the time of contact, which we take as time $0$. Since $|h_*|^2=2\mu\rho+2E_*\rho^2+Q_*$ and $\delta<4\mu$, such states exist, and $|h_*|\asymp\sqrt\rho$ for $\delta\le\mu$. The energies lie in the band because
$|\ell|/Y_*\lesssim1/K$ and $W_*\lesssim1/B$. The binary is very eccentric, with apocenter direction near $-g$. Indeed, for the eccentricity vector $\mathcal A=v\times h/\mu-x/s$, which points to the pericenter,
\[
 \mathcal A_*=\Bigl(\frac{|h_*|^2}{\mu\rho}-1\Bigr)\omega_*-\frac{v_{r,*}}{\mu}\,h_*\times\omega_*,\qquad
 |v_{r,*}|=\frac{\sqrt{-Q_*}}{\rho}\le\sqrt{\delta/\rho},
\]
so $|\mathcal A_*-\omega_*|\lesssim\sqrt\delta+\rho$.

\begin{lemma}\label{lem:control}
Let $0<V_0<V_1$, let $E_0<E_1<0$ and $0<b_0<b_1$. There are $C,c,B_0>0$ such that for $B\ge B_0$ and every collision-free motion on an interval containing $0$ with
$E(0)\in[E_0,E_1]$, $|U(0)|\in[V_0,V_1]$ and $|y\times U|(0)\in[b_0B,b_1B]$, at all times $t$ of the interval
\begin{gather*}
 Y\ge cB,\quad s\le C,\quad (Y^2/2)''\ge c,\quad|U-U(0)|\le CB^{-1},\\
 |E-E(0)|,\ |h-h(0)|,\ |y\times U-(y\times U)(0)|,\ |\mathcal A-\mathcal A(0)|\le CB^{-2},\quad\int_u^tY^{-3}\,dr\le CB^{-2}
\end{gather*}
for every earlier time $u$ of the interval, where $r$ is the time variable of integration.
\end{lemma}
The proof, in Appendix~\ref{app:control}, is a continuation argument that uses conservation of $J$. It applies to the motion through a state of $\mathcal F_\rho$. It also shows that
$|\dot E|+|\dot h|+|\dot{\mathcal A}|\lesssim Y^{-3}$ and that the direction of $y\times U$ stays within $\xi$ of $-e_2$.
For $\sqrt\rho\le B^{-2}$ it gives $|h|\lesssim B^{-2}$. By convexity of $Y^2$, and since $\dot Y(0)=V>0$, the value $Y=L$ is crossed at most once inward and at most once outward.

\subsection{The sign of the torque}
Put $w=Y^{-3}$, $n=y/Y$ and $n_i=n\cdot e_i$. Expanding $F$ to first order in $x/Y$,
\[
 F=Gm_3w\bigl(3(n\cdot x)n-x\bigr)+O(ws^2/Y).
\]
From $x=-s\mathcal A+s\,v\times h/\mu$,
\[
 |x+sg|\le s|\mathcal A-g|+s|v||h|/\mu\lesssim|\mathcal A-g|+B^{-2}\lesssim\xi .
\]
The direction of $x$ itself need not be close to $-g$ near pericenter. Since $\dot h=x\times F$,
\begin{equation}\label{torque}
 \dot h=3Gm_3\,ws^2(g\cdot n)(g\times n)+O(\xi w),\qquad
 e_1\cdot(g\cdot n)(g\times n)=\tfrac12(n_3^2-n_2^2).
\end{equation}
By Lemma~\ref{lem:control}, $|n_2|\lesssim\xi$ throughout, because $n\perp y\times U$. Hence, at all times,
\begin{equation}\label{loss}
 e_1\cdot\dot h\ge-C\xi w.
\end{equation}
Where $Y\ge KB$ we have $|U_\perp|\lesssim1/K$, so $|\dot Y|\ge c$. Call the times $t\le0$ with $Y\ge KB$ and $\dot Y>0$ the \emph{outgoing
branch}. It is an interval ending at $0$. There $U$ is close to $U_*$ and hence to $Vn_*$, and
$U=\dot Yn+U_\perp$ with $U_\perp$ small, so $n$ is close to $e_3$. At $n=e_3$ we have $(g\cdot n)(g\times n)=e_1/2$.
So for both $q=e_1$ and $q=-\hat h_*$, on the outgoing branch,
\begin{equation}\label{gain}
 q\cdot\dot h\ge c_1ws^2-C\xi w .
\end{equation}

For $t_1<t_2\le0$ on the outgoing branch let $\Lambda=\Lambda(t_1,t_2)=\int_{t_1}^{t_2}w\,dt$. Suppose that
\begin{equation}\label{ends}
 D(t_1)\ge0\ge D(t_2)\qquad\text{or}\qquad w(t_1)+w(t_2)\le\Lambda .
\end{equation}
Then $\int_{t_1}^{t_2}ws^2\,dt\ge c\Lambda$. This follows by integrating $w\dot D$ and is proved in Appendix~\ref{app:control}. By \eqref{gain}, for $\xi$ small, \eqref{ends} implies
\begin{equation}\label{spin}
 q\cdot\bigl(h(t_2)-h(t_1)\bigr)\ge c_2\Lambda(t_1,t_2),\qquad q\in\{e_1,-\hat h_*\}.
\end{equation}

\subsection{The contacts are first contacts, and are missed}
\begin{lemma}\label{lem:first}
There is $c_0>0$, depending on the constants fixed before $\rho_0$, such that the following holds for every motion on an interval $I\subset(-\infty,0]$ containing $0$ whose state at time $0$ is in $\mathcal F_\rho$.
\begin{enumerate}
\item[(i)] All pairs are at distance greater than $\rho$ at all times $t<0$ in $I$.
\item[(ii)] At times $t\in I$ with $\dot Y\ge0$ and $KB\le Y\le Y_*/2$ we have $Q>0$.
\item[(iii)] At times $t\in I$ with $\dot Y\le0$ or $Y\le KB$ we have $|h|\ge c_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Early times.} Let $t_L$ be the outward crossing of $Y=L$, if the existing past reaches it. Appendix~\ref{app:control} deduces from \eqref{loss} and \eqref{spin} that
\begin{equation}\label{gainL}
 q\cdot(h_*-h(t_L))\ge c_3L^{-2}\quad(KB\le L\le Y_*/2),
\end{equation}
\begin{equation}\label{early}
 |h(t)|\ge\tfrac12c_3(KB)^{-2}\quad\text{and}\quad s(t)\ge c(KB)^{-4}>\rho\qquad(t\le t_{KB}).
\end{equation}
The times in (iii) are those with $t\le t_{KB}$, since $\dot Y\ne0$ when $Y\ge KB$. This proves (iii), and $s\le\rho$ at a time $t<0$ is possible only on the outgoing branch.

\emph{Outgoing branch.} Suppose that $s(t)\le\rho$ for some $t<0$. Since $\dot s(0)<0$, $s>\rho$ just before $0$. Let $t_1<0$ be the last time before $0$ with $s=\rho$.
Then $D(t_1)\ge0>D(0)$. By \eqref{deriv} there is a fixed $s_0>0$ with $\dot D>0$ whenever $s\le s_0$. So $s$ must exceed $s_0$ between $t_1$ and $0$, and then must
decrease through $[s_0/2,s_0]$, where $|v|$ is bounded. This takes at least a fixed time. Since $w\ge w_*=Y_*^{-3}$ on the outgoing branch, $\Lambda=\Lambda(t_1,0)\ge cw_*$. Apply \eqref{spin} with
$q=-\hat h_*$ to get $|h(t_1)|\ge|h_*|+c_2\Lambda$. Also $|E(t_1)-E_*|\lesssim\Lambda$. Hence
\begin{equation}\label{Qgain}
 Q(t_1)-Q_*\ge2c_2|h_*|\Lambda-C\rho^2\Lambda\ge c_4\sqrt\rho\,\Lambda .
\end{equation}
By \eqref{family}, $-Q_*\le\delta\sqrt\rho\,w_*\le C\delta\sqrt\rho\,\Lambda$, so $Q(t_1)>0$ for $\delta$ small. But $Q(t_1)=-D(t_1)^2\le0$ because $s(t_1)=\rho$.
This contradiction shows that $s>\rho$ throughout the existing past. The other two distances are $\gtrsim B$. This proves (i).

\emph{The switch.} At a time as in (ii) put $L=Y(t)$, so that $t=t_L$. The argument for \eqref{Qgain}, with \eqref{gainL} and $q=-\hat h_*$, gives
$Q(t_L)-Q_*\ge c_5\sqrt\rho\,L^{-2}$, while $-Q_*\le\delta\sqrt\rho\,(2L)^{-3}$. So $Q(t_L)>0$.
\end{proof}

\subsection{The launch set and its flux}
\begin{lemma}\label{lem:patch}
There is a band \eqref{band} such that for arbitrarily large radii $R\ge4C_0$ there are a choice of the constants above, a bound $u_1$, a compact set $\cK$ of launches and a bounded open set $\mathcal O$ of states containing $\cK$ such that
\begin{enumerate}
\item[(i)] every launch with $Y=R$ in $\mathcal O$ is a first entry that comes from infinity and satisfies \eqref{band} and $|U|\le u_1$,
\item[(ii)] every state in $\mathcal F_\rho$ with $0<\rho\le\rho_0$ is the state at the first contact, at a time $t_*>0$, of a trajectory launched in $\cK$,
\item[(iii)] if in \textup{(ii)} the motion is complete, then for all $R\le L\le Y_*/2$ the last exit $\tau_L$, if it exists, satisfies $\tau_L<t_*$, and the pair whose channel is entered at $\tau_L$ is not predicted to come within $\rho$.
\end{enumerate}
\end{lemma}
\begin{lemma}\label{lem:familyflux}
In Lemma~\ref{lem:patch} the choices can be made so that, for some $c>0$, all $0<\rho\le\rho_0$ and $A_1\le\alpha<\beta$, the launches in $\cK$ whose state at the first contact is in $\mathcal F_\rho$ with $\alpha<Y_*<\beta$ have flux at least $c(\beta-\alpha)m(\beta)$.
\end{lemma}
Both are proved in Appendix~\ref{app:control}.

\paragraph{The law in (i).} Let $\chi$ be a smooth function on phase space with values in $[0,1]$ that is positive exactly on $\mathcal O$ and equals $1$ on $\cK$. Its flux integral is positive by Lemma~\ref{lem:familyflux}, and finite because $\mathcal O$ is bounded.
Normalizing gives a law as in Theorem~\ref{thm:lower}(i).

\paragraph{Lower bounds.} Use Lemma~\ref{lem:patch} with $R\ge R_0$, so that Theorem~\ref{thm:upper} applies, and take $A$ at least $A_1$ and at least the constant $A$ there. Take a law as in (ii). For $0<\rho\le\rho_0$ and $A_1\le\alpha<\beta$, Lemma~\ref{lem:familyflux} gives
\begin{equation}\label{lowerdens}
 \Prob(\text{the first contact is in }\mathcal F_\rho,\ \alpha<Y_*<\beta)\ge\eta c(\beta-\alpha)m(\beta).
\end{equation}
For $\beta\le2\alpha$ we have $m(\beta)\ge m(\alpha)/8$, which is the localized lower bound. Now let $L\ge R$, let $\rho$ be so small that $N\ge A_1$, and put $S=\max(L,N)$, $\alpha=2S$ and $\beta=4S$. For a contact as in \eqref{lowerdens} we have $L\le Y_*/2$.
By Theorem~\ref{thm:upper} the motion is almost surely complete and $\tau_L$ exists. By Lemma~\ref{lem:patch}(iii) the contact is then missed. Therefore
\[
 M(L)\ge\eta c\cdot2S\cdot\sqrt\rho\,(4S)^{-3}=\tfrac{\eta c}{32}\sqrt\rho\,\max(L,N)^{-2}.
\]
Taking $L=R\le N$ gives $P\ge M(R)\ge c'\sqrt\rho\,N^{-2}=c'\rho^{5/6}$. 
\paragraph{Reported contacts.} The bound \eqref{captured} holds for every admissible law once $R\ge R_0$. Let $A$ be as in the proof of Theorem~\ref{thm:upper}. The difference $P-M(L)$ is the probability that a contact occurs and is reported. If it occurs by time $\tau_A$, use \eqref{pre}. If it
occurs after $\tau_A$ and no later than $\tau_L$, then $Z\le L$ by Lemma~\ref{lem:exit}(ii), and \eqref{near} gives $O(\rho L)$. Otherwise there is no contact up to $\tau_L$ and the pair is predicted to make contact.
By Lemma~\ref{lem:kepler} then $Q\le0$ at $\tau_L$, hence $|h|^2\le2\mu\rho$, since $E<0$. By Lemma~\ref{lem:switch} this has probability $O(\rho)$. With the upper bounds in Theorem~\ref{thm:upper} this completes the proof. \qed

\begin{proof}[Proof of Corollary~\ref{cor:miss}]
The first comparison divides the bounds for $M(L)$ by those for $P$, since
\[
 \sqrt\rho\,\max(L,N)^{-2}=\rho^{5/6}\min\bigl(1,(N/L)^2\bigr).
\]
The second divides \eqref{captured} by $P\ge c\rho^{5/6}$.
\end{proof}

\section{Scope and limitations}\label{sec:scope}
The lower bounds and Corollary~\ref{cor:miss} need a density bounded below on all of $\cK$, which consists of distant passages of very eccentric binaries. They fail for some admissible laws, such as those supported near sufficiently distant passages of a circular binary. We do not estimate how often launches in $\cK$ occur in a physical population. The constants are not computed, so the theorems give no numerical tolerance at a given $\rho$. We do not know whether the exponent $11/12$ is attained. Nonnegative energies, laws specified at infinite separation and laws on a single energy level are not covered.

\section{Formal verification}\label{sec:formal}
Every numbered theorem, lemma and corollary of this paper is checked in Lean~4 with Mathlib, for arbitrary positive masses. Table~\ref{tab} gives the declarations. They are in the namespace \texttt{Stellar.First}
of the \href{https://github.com/6/clank-lab/tree/three-body-first-contact-v1/results/three-body-first-contact}{accompanying project}. Their proofs use only the three standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and were replayed from an export by the independent
checker nanoda. The file \texttt{FirstDefs.lean} defines the Newtonian system in Jacobi coordinates, the flux, first entries and the events. The file \texttt{Challenge.lean} writes these definitions out in Mathlib's terms, checks that the equations of motion are Newton's for three bodies in space, and restates the theorems. The commands \texttt{lake exe cache get} and \texttt{lake build} in the folder \texttt{lean} repeat the check. The printed proofs are not themselves the checked ones. Lean sometimes takes a different route.

\begin{table}[!ht]
\centering
\begin{tabular}{lll}
Statement & Lean declaration & File\\\hline
Theorem~\ref{thm:upper} & \texttt{upper\_bounds} & \texttt{FirstTheorem}\\
Theorem~\ref{thm:lower} & \texttt{matching\_population} & \texttt{FirstTheorem}\\
Corollary~\ref{cor:miss} & \texttt{missed\_fraction} & \texttt{FirstTheorem}\\
Corollary~\ref{cor:miss} for one smooth law & \texttt{almost\_all\_missed} & \texttt{FirstTheorem}\\
Measurability of contact events & \texttt{hit\_measurable} & \texttt{FirstMeasurable}\\
 & \texttt{at\_measurable} & \\
Measurability of $P_{\rm pre}$ and $M(L)$ & \texttt{pre\_nullMeasurable} & \texttt{FirstMeasurable}\\
 & \texttt{miss\_nullMeasurable} & \\
Lemma~\ref{lem:kepler} & \texttt{kepler\_spin} & \texttt{FirstExit}\\
Lemma~\ref{lem:tube} & \texttt{tube} & \texttt{FirstTube}\\
Lemma~\ref{lem:contact} & \texttt{contact\_count} & \texttt{FirstStatements}\\
Lemma~\ref{lem:switch} & \texttt{switch\_count} & \texttt{FirstStatements}\\
Lemma~\ref{lem:launch} & \texttt{launch\_count} & \texttt{FirstStatements}\\
Lemma~\ref{lem:fast} & \texttt{contact\_constraints} & \texttt{FirstStatements}\\
Lemma~\ref{lem:graze} & \texttt{contact\_grazing} & \texttt{FirstStatements}\\
Lemma~\ref{lem:exit}(i) & \texttt{contact\_or\_exits} & \texttt{FirstStatements}\\
Lemma~\ref{lem:exit}(ii) & \texttt{after\_exit} & \texttt{FirstExit}\\
Lemma~\ref{lem:exit}(iii) & \texttt{returning} & \texttt{FirstExit}\\
Lemma~\ref{lem:control} & \texttt{bootstrap} & \texttt{FirstBootstrap}\\
Lemma~\ref{lem:first} & \texttt{no\_earlier} & \texttt{FirstTorque}\\
Lemma~\ref{lem:patch} & \texttt{patch} & \texttt{FirstStatements}\\
Lemma~\ref{lem:familyflux} & \texttt{patch\_flux} & \texttt{FirstStatements}\\
\end{tabular}
\caption{Statements checked in Lean.}\label{tab}
\end{table}
\FloatBarrier

\begin{appendices}
\section{Transport}\label{app:transport}
\begin{proof}[Proof of Lemma~\ref{lem:tube}]
Change the force at separations below $\rho$ to a continuously differentiable bounded force that depends only on the positions. The new flow $\varphi_t$ is complete and continuously differentiable, and agrees with the exact motion as long as all separations are at least $\rho$.
So $\Psi(z,t)=\varphi_t(z)$ on $\mathcal W(B_0)$. The new vector field is still divergence free, because positions change by velocities and velocities by a function of the positions. Hence $|\det D\varphi_t|=1$.

Parametrize the launches by $(x,v,n,U)$. At $t=0$ the map $(z,t)\mapsto\varphi_t(z)$ has Jacobian $R^2|n\cdot U|$ in absolute value, since $y$ moves off the sphere with radial speed $n\cdot U$. At other times the Jacobian is the same, because
$\varphi_t$ preserves volume and carries the vector field to itself. So the map pulls volume back to $d\Phi\,dt$.

On $\mathcal W(B_0)$ it is injective. Indeed, if $\Psi(z,t)=\Psi(z',t')$ with $t>t'$, then
$z=\Psi(z',-(t-t'))$ lies in the strict past of $z'\in\cL$, where $Y>R$, but $Y=R$ at $z$. If $t=t'$, then $z=z'$. The claim is the change of variables formula on $\mathcal W(B_0)\cap\Psi^{-1}(B)$.
\end{proof}

\section{Layers}\label{app:layers}
\begin{proof}[Proof of Lemma~\ref{lem:contact}]
Fix all parameters. Constants in $O(\cdot)$ may depend on them in this proof, including $\rho$, but not on $\varepsilon$ or the trajectory. Up to the first contact all separations are at least $\rho$, so by \eqref{band} all speeds and accelerations are bounded. Let the contact occur at a time $t_*>\varepsilon$.
At $t_*$ we have $s=\rho$ and the other two distances are at least $\rho$, so $Y\ge\rho/2$, and for small $\varepsilon$ we have $Y\ge\rho/4$ on $(t_*-\varepsilon,t_*)$.
At times $t\in(t_*-\varepsilon,t_*)$ the conditions \eqref{box} hold up to errors $O(\varepsilon)$, and by Taylor's formula
\begin{equation}\label{layer}
 \rho<s\le\rho+\varepsilon|v_r|+O(\varepsilon^2).
\end{equation}
Let $B_\varepsilon$ be the set of states in the band with these properties. Every launch in the event with $t_*>\varepsilon$ spends at least the time $\varepsilon$ in $B_\varepsilon$ before contact. By Lemma~\ref{lem:tube} and Markov's inequality
\[
 \varepsilon\,\Prob(\text{the event, and }t_*>\varepsilon)\le\kappa\vol(B_\varepsilon).
\]
It remains to show $\vol(B_\varepsilon)\le C(\beta-\alpha)\min(\lambda,1)e\,\varepsilon+O(\varepsilon^2)$, since the events increase to the whole event as $\varepsilon\to0$.

\emph{Inner variables.} Fix $y$ and $U$. For given $x$ and $v_r$ the band confines $|v_\perp|^2$ to an interval of length $2(H_1-H_0)/a$, so $v_\perp$ lies in a set of area $O(1)$ with constant depending only on the masses and the band. By \eqref{layer} the vector $x$
ranges over a shell of volume $4\pi\rho^2\varepsilon|v_r|+O(\varepsilon^2)$. Integrating over $v_r$ with $\rho^2v_r^2\le e+O(\varepsilon)$ gives $O(e\,\varepsilon)+O(\varepsilon^2)$ by \eqref{cancel}, where the constant in the first term does not depend on $\rho$. To apply Fubini's theorem in this order one rotates $v$ into the frame of $x$.

\emph{Outer variables.} For given $y$ let $u=n\cdot U$. Then $|u|\le\lambda+O(\varepsilon)$ and $Y|U_\perp|(1+|u|)\le K+O(\varepsilon)$. So $U$ ranges over a set of volume at most
\[
 \frac{\pi K^2}{Y^2}\int_{|u|\le\lambda}\frac{du}{(1+|u|)^2}+O(\varepsilon)\le\frac{2\pi K^2}{Y^2}\min(\lambda,1)+O(\varepsilon),
\]
and the integral of $Y^{-2}$ over the shell $\alpha\le Y\le\beta$ is $4\pi(\beta-\alpha)$. Multiplying the two volumes proves the claim.
\end{proof}
\begin{proof}[Proof of Lemma~\ref{lem:switch}]
The same argument applies to the layer
\[
 |Y-L|\le\varepsilon|\dot Y|+O(\varepsilon^2),\quad |h|^2\le e+O(\varepsilon),\quad s\le C_0+O(\varepsilon),\quad|y\times U|\le K+O(\varepsilon).
\]
Fix $x$, $v$, $n$ and $U_\perp$. The band confines $\dot Y^2$ to an interval of bounded length up to $O(\varepsilon)$, so $\int|\dot Y|\,d\dot Y=O(1)$, and the shell in $y$ contributes $L^2\varepsilon|\dot Y|$ per unit of solid angle. The vector $U_\perp$ ranges over an area $O(L^{-2})$, which cancels the factor $L^2$.
For given $x$ the component of $v$ perpendicular to $x$ ranges over an area $O(e/s^2)$, and $E<0$ gives $|v_r|\lesssim s^{-1/2}$. So $(x,v)$ ranges over a volume
$O\bigl(e\int_0^{2C_0}s^{-1/2}ds\bigr)=O(e)$. Hence the layer has volume at most $Ce\varepsilon+O(\varepsilon^2)$, with $C$ independent of $L$.
\end{proof}
\begin{proof}[Proof of Lemma~\ref{lem:launch}]
At fixed $x$, $n$ and $U$ with $|U|\le u_0$, the band confines $|v|^2$ to an interval of bounded
length whose upper end is $O(1+s^{-1})$, so $v$ lies in a set of volume $O(1+s^{-1/2})$. The density of $\Prob$ with respect to $d^3x\,d^3v\,d\Omega_n\,d^3U$ is at most $\kappa R^2u_0$. As $s<C_0$ at launch,
$\Prob(s(0)\le r)\lesssim\int_0^{\min(r,C_0)}(1+s^{-1/2})s^2\,ds\lesssim r^{3/2}$.
\end{proof}

\section{Fast outer bodies}\label{app:fast}
\begin{proof}[Proof of Lemma~\ref{lem:fast}]
Let $t_*$ be the time of the contact. Since $t_*>0$ and there is no earlier contact, all pairs are at distance at least $\rho$ at $t_*$, by continuity. As $H<0$, this gives
\begin{equation}\label{hit}
 |v|+|U|\lesssim\rho^{-1/2},\qquad |h|\lesssim\sqrt\rho ,\qquad D^2\le\rho^2|v|^2\lesssim\rho .
\end{equation}
This is the second claim. Put $\beta=|U(t_*)|$. By \eqref{HJ}, $|y\times U|\le(|J|+a|h|)/b$ is bounded, which proves the first claim if $\beta$ is bounded. By \eqref{hit}, $\beta|h|\lesssim1$. So it suffices to find constants $B_1$ and $K$ such that
$\beta|J|\le K$ whenever $\beta\ge B_1$.

Suppose $\beta\ge B_1$ and $\beta|J|>K$. We derive a contradiction for suitable constants $A_1$, $K$, $B_1$, chosen in this order. By \eqref{hit}, $\beta\lesssim\rho^{-1/2}$, so at $t_*$
\[
 s=\rho\lesssim\beta^{-2},\qquad|h|\lesssim\beta^{-1},\qquad Y\ge|y\times U|/\beta\ge\bigl(K/\beta-C/\beta\bigr)/(b\beta)\gtrsim K\beta^{-2}.
\]
Go backward from $t_*$ for as long as the time is nonnegative and
\begin{equation}\label{boot}
 \beta/2\le|U|\le2\beta,\qquad Y\ge A_1\beta^{-2},\qquad s\le Y/4 .
\end{equation}
These hold strictly at $t_*$ for $K$ large. While they hold, $W\lesssim1/Y\le\beta^2/A_1$, so \eqref{HJ} and $H<0$ give $aE\le-b\beta^2/8+C\beta^2/A_1\le-c\beta^2$ for $A_1$ large. Hence
$s\le\mu/|E|\le C\beta^{-2}$ and $|h|\le\sqrt{2\mu s}\le C/\beta$, with $C$ independent of $K$. As $J$ is conserved, $|y\times U|\gtrsim K/\beta$, so $Y\ge cK\beta^{-2}$. For $K$ large
this strictly improves the last two conditions in \eqref{boot}.

By \eqref{force}, $(Y^2/2)''=|U|^2+y\cdot\dot U\ge\beta^2/4-C/Y\ge\beta^2/8$ for $K$ large. Let $Y_{\min}$ be the minimum of $Y$ on a compact subinterval, attained at $t_m$. Whether or not $t_m$ is an endpoint,
the first-order term in the expansion at $t_m$ is nonnegative, so $Y^2\ge Y_{\min}^2+\beta^2(t-t_m)^2/8$. Hence
\[
 \int|\dot U|\,dt\lesssim\int\frac{dt}{Y_{\min}^2+\beta^2(t-t_m)^2/8}\lesssim\frac1{\beta Y_{\min}}\lesssim\frac\beta K .
\]
For $K$ large this strictly improves the first condition in \eqref{boot}. The motion is regular on $[0,t_*]$, so \eqref{boot} holds down to $t=0$. At launch the chosen
pair then has $s\le C\beta^{-2}<C_0$ for $B_1$ large. Every other pair than the launched binary is at distance greater than $C_0$ at launch, so the chosen pair is the launched binary, and $|U(0)|\le u_0$. But $|U(0)|\ge\beta/2>u_0$ for $B_1>2u_0$.
This is a contradiction.
\end{proof}

\section{Last exits}\label{app:exit}
\begin{proof}[Proof of Lemma~\ref{lem:exit}]
(i) Consider launches without contact. Along them all separations exceed $\rho$, so by \eqref{band} all speeds and accelerations are bounded, and the motion exists for all $t\ge0$. Fix $L\ge R$. Outside the channels at radius $L+1$ some pair is at distance at most $C_0/2$, so $Y\le L+1$ in its labeling.
The states in the band that are outside these channels and have all separations greater than $\rho$ therefore form a bounded set, which has finite volume. By Lemma~\ref{lem:tube} almost every launch without contact spends a finite total time in it. Since speeds are bounded, each visit to the complement of the channels at radius $L$ is
followed by a fixed positive time outside the channels at radius $L+1$. So the times of such visits are bounded. They form a closed set, because channels are open, and it contains $t=0$. So there is a last one, $\tau_L$. It suffices to treat integers $L$ and $L=R$, since for other values of $L$ the set of times is closed and is contained in the one for a larger integer.

(ii) In a channel at radius $L\ge A_0$, \eqref{force} and \eqref{ext} give
\[
 \ddot Y=|U_\perp|^2/Y+(y/Y)\cdot\dot U=-GM/Y^2+O(Y^{-3}),
\]
so $-CY^{-2}\le\ddot Y\le-cY^{-2}$ for $A_0$ large. After $\tau_L$ the trajectory is always in a channel. By continuity it stays in one, and $Y=L$ at $\tau_L$. Hence $Y>L$ and $\ddot Y<0$ afterward. If $\dot Y\le0$ at some such time, then $Y$ would return to $L$ in finite time. So
$\dot Y>0$. If $Y$ stayed bounded, then $\ddot Y$ would be bounded above by a negative constant, again impossible. So $Y$ increases to infinity.

(iii) Let the trajectory be in a channel at radius $L$ at time $t\in[0,t_1]$. The maximal interval around $t$ on which it stays there is contained in $(0,t_1)$, and $Y=L$ at both ends.
Since $\ddot Y<0$ on it, there is one turning time $t_m$. Integrating $(\dot Y^2/2)'=\ddot Y\dot Y$ between $t$ and $t_m$, on a leg where $Y$ is monotone, gives
\[
 \tfrac12\dot Y(t)^2\le C\int_{Y(t)}^{Y(t_m)}\frac{dY}{Y^2}\le\frac C{Y(t)} ,
\]
and $|y\cdot U|=Y|\dot Y|$.
\end{proof}
\paragraph{Measurability.} Let $\varphi_t$ be the flow in Appendix~\ref{app:transport} with $\rho/2$ in place of $\rho$. A launch $z$ has a contact exactly when some separation is at most $\rho$ at some state $\varphi_t(z)$ with $t\ge0$. For $t$ in a compact interval this is a closed condition on $z$, so the event is a countable union
of closed sets. First contacts are treated in the same way. On complete motions, which are almost all, the flows for $\rho=1/j$ with $j\to\infty$ describe the motion at all times, and $\{\tau_L\ge t\}$ is again given by countably many closed conditions, because the complement of the channels is closed. So $\tau_L$ and the state at $\tau_L$ are measurable.
The set of states from which the isolated binary comes within $\rho$ is a countable union of closed sets by the same argument for the Kepler flow.

\section{Control of the constructed trajectories}\label{app:control}
\begin{proof}[Proof of Lemma~\ref{lem:control}]
Let $E_{\rm b}\subset(-\infty,0)$ and $V_{\rm b}\subset(0,\infty)$ be compact intervals containing $[E_0,E_1]$ and $[V_0,V_1]$ in their interiors. Let $Y_{\rm b}$ be a constant such that $s\le Y/4$ whenever $E\in E_{\rm b}$ and $Y\ge Y_{\rm b}$.
On an interval around $0$ on which
\begin{equation}\label{boot2}
 E\in E_{\rm b},\qquad|U|\in V_{\rm b},\qquad Y\ge Y_{\rm b},
\end{equation}
we have $s\lesssim1$, $|v|\lesssim s^{-1/2}$ and $|h|\lesssim1$, with constants independent of $B$. At time $0$, \eqref{boot2} holds strictly for $B$ large, since $Y|U|\ge|y\times U|$.

By conservation of $J$, $y\times U$ differs from its value at time $0$ by $(a/b)|h-h(0)|\lesssim1$. So $|y\times U|\asymp B$ and $Y\gtrsim B$. Then \eqref{force} gives $(Y^2/2)''=|U|^2+y\cdot\dot U\ge c$ for $B$ large. Expanding at the minimum on any compact
subinterval, as in Appendix~\ref{app:fast}, gives $Y^2\ge Y_{\min}^2+c(t-t_m)^2$ with $Y_{\min}\gtrsim B$. This implies $\int Y^{-k}dt\lesssim_kB^{1-k}$ for $k>1$.

Hence $|U-U(0)|\lesssim\int Y^{-2}dt\lesssim B^{-1}$. By \eqref{deriv} and \eqref{force}, $|\dot E|\lesssim s^{-1/2}\cdot sY^{-3}$ and $|\dot h|\lesssim s\cdot sY^{-3}$. The derivative of $\mathcal A$ vanishes for Kepler motion, so
\[
 \mu\dot{\mathcal A}=F\times h+v\times\dot h,\qquad|\dot{\mathcal A}|\lesssim(s\cdot s^{1/2}+s^{-1/2}\cdot s^2)Y^{-3}.
\]
All three are $O(Y^{-3})$, uniformly as $s\to0$, and their integrals are $O(B^{-2})$. By conservation of $J$ the same bound holds for $y\times U-(y\times U)(0)$. For $B$ large this strictly improves \eqref{boot2}. So \eqref{boot2}, and with it all these bounds, holds on the whole interval.
\end{proof}
For a state of $\mathcal F_\rho$ we have $y_*\times U_*=-V\,n_*\times\ell$. This is within a small multiple of $B$ of $-VB\,e_3\times e_1=-VBe_2$ when $\theta$ is small, and $|U_*|^2=V^2(1+|\ell|^2/Y_*^2)$.
So Lemma~\ref{lem:control} applies, and the direction of $y\times U$ stays within $\xi$ of $-e_2$.

\paragraph{The weighted average of $s^2$.} Assume \eqref{ends} on an interval of the outgoing branch. By \eqref{deriv},
\[
 \mu\int_{t_1}^{t_2}\frac ws\,dt=[wD]_{t_1}^{t_2}-\int_{t_1}^{t_2}\dot wD\,dt-\int_{t_1}^{t_2}w(2E+x\cdot F)\,dt\le[wD]_{t_1}^{t_2}+C\Lambda,
\]
since $|\dot w|\lesssim w$ and $D$, $E$ are bounded.
Under either alternative in \eqref{ends}, $[wD]_{t_1}^{t_2}\lesssim\Lambda$. Then $\int w/s\le C_2\Lambda$. For $s,\zeta>0$ we have $s^2+2\zeta^3/s-3\zeta^2=(s-\zeta)^2(s+2\zeta)/s\ge0$. With $\zeta=1/C_2$ this gives
$\int ws^2\ge C_2^{-2}\Lambda$.

\paragraph{Proof of \eqref{gainL} and \eqref{early}.} Let $KB\le L\le Y_*/2$ and suppose that the existing past reaches an outward crossing $t_L$ of $Y=L$. Since $c\le\dot Y\lesssim1$ on
$[t_L,0]$, we have $\Lambda(t_L,0)\asymp L^{-2}$. This exceeds $w(t_L)+w(0)\le2L^{-3}$ for $B$ large, so \eqref{ends} holds and \eqref{spin} gives \eqref{gainL}.
Take $L=KB$ and $q=e_1$. Since $e_1\cdot h_*<0$, we get $e_1\cdot h(t_{KB})\le-c_3(KB)^{-2}$. By \eqref{loss} and Lemma~\ref{lem:control}, $e_1\cdot h$
is larger than this by at most $C'\xi B^{-2}$ at any earlier time. As $\xi$ was chosen after $K$ with $C'\xi\le c_3/(2K^2)$, for all $t\le t_{KB}$
\[
 |h(t)|\ge\tfrac12c_3(KB)^{-2},\qquad\text{and therefore}\qquad s(t)\ge|h(t)|^2/(2\mu)\ge c(KB)^{-4}>\rho
\]
for $\rho_0$ small.

\begin{proof}[Proof of Lemma~\ref{lem:patch}]
By Lemma~\ref{lem:first}(i) the backward motion from a state of $\mathcal F_\rho$ has no finite singularity, since all distances stay above $\rho$. So it exists for all $t<0$. By Lemma~\ref{lem:control}, $Y^2$ is strictly convex with $(Y^2/2)''\ge c$, so $Y\to\infty$ as $t\to-\infty$ and $Y$ has one minimum. There $\dot Y=0$, so $Y|U|=|y\times U|\lesssim B$ and the minimum is below $R$.
Since $Y_*>R$, there is exactly one inward crossing $z$ of $Y=R$ before time $0$.

\emph{The set $\cK$.} By Lemma~\ref{lem:first}(iii), $|h|\ge c_0$ at $z$. Lemma~\ref{lem:control} bounds $E$, $|U|$ and $|y\times U|/B$ there, above and below. So $s$ and $|v|$ are bounded above and $s\ge|h|^2/(2\mu)$ is bounded below. These bounds do not depend on $\rho$ or $Y_*$. Let $\cK$ be the set of launches with $y\cdot U\le0$ given by the corresponding closed inequalities, and $\mathcal O$ the set of
states with $y\cdot U<0$ given by slightly weaker open ones, with $|h|>c_0/2$. Then $\cK$ is compact and $\mathcal O$ is open and bounded. Since $|y\times U|\lesssim B$ and $|U|\gtrsim1$, the inequality $y\cdot U\le0$ on $\cK$ is strict for $R/B$ large.

\emph{Proof of \textup{(i)}.} Take a launch in $\mathcal O$. The energies lie in the interior of the band. Lemma~\ref{lem:control} applies to its past with somewhat larger intervals. By convexity $Y$ is strictly decreasing on $(-\infty,0]$, so $Y>R$ for $t<0$, and in the past $|y\cdot U|$ and $Y$ grow at least linearly. So
\[
 |h-h(0)|\lesssim\int Y^{-3}\,dt\lesssim R^{-2},
\]
which is less than $c_0/4$ for $R$ large. This keeps $|h|$ and hence $s$ bounded below. So the past is complete and stays in the channel, and by \eqref{force} $U$ converges. The limit is nonzero because $|U|$ is bounded below.

\emph{Proof of \textup{(ii)}.} The crossing $z$ is in $\cK$, and by Lemma~\ref{lem:first}(i) the state in $\mathcal F_\rho$ is its first contact.

\emph{Proof of \textup{(iii)}.} Before the contact the trajectory goes from $Y=R$ inward through the minimum of $Y$ and outward to $Y_*\ge2L$. By convexity $Y$ is increasing after the minimum for as long as the motion exists. So the last exit from radius $L$ is the outward crossing of $Y=L$, which precedes the contact. By Lemma~\ref{lem:first}(ii) we have $Q>0$ there, and $s>\rho$. By Lemma~\ref{lem:kepler} no contact is predicted.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:familyflux}]
Let $G_\varepsilon$ be the set of states with $D<0$ and $\rho<s\le\rho+\frac14\varepsilon|D|/\rho$ that satisfy all conditions of \eqref{family} and the conditions on $E$, $V$ and $\alpha<Y<\beta$ with slightly smaller tolerances, where $-Q$ is replaced by $D^2$. For small $\varepsilon$, depending on $\rho$, $\alpha$ and $\beta$, a state in $G_\varepsilon$ reaches $s=\rho$ within time $\varepsilon$, and then it is in $\mathcal F_\rho$.
By Lemma~\ref{lem:patch}(ii) it lies on a trajectory launched in $\cK$, before its first contact, and by uniqueness at a time within $\varepsilon$ of that contact. So Lemma~\ref{lem:tube} with $B_0$ the whole set $\cK$ gives
\[
 \vol(G_\varepsilon)\le\varepsilon\,\Phi(\text{launches in }\cK\text{ with first contact in }\mathcal F_\rho,\ \alpha<Y_*<\beta).
\]
To bound the volume from below fix $x$ in the shell and $y,U$. Since $\delta<4\mu$ there is $d>0$ with $3d\le\min(\delta/2,2\mu-\delta/2)$. Keep only states with $D^2/m(Y)$ between $\delta/2+d$ and $\delta/2+2d$. As $D^2=s^2v_r^2$, this gives $v_r$ an interval on which $|v_r|\asymp\sqrt{m(Y)}/\rho$, of length $\asymp\sqrt{m(Y)}/\rho$. The condition on $E$ confines $|v_\perp|^2$ to an interval of length bounded below, and the one on $\hat h$ confines its angle to an interval of length bounded below. This interval consists of positive values for $\rho_0$ small, because $|v_\perp|^2=2E+(2\mu s-D^2)/s^2$ and $2\mu s-D^2\ge d\rho$.
The shell in $x$ has thickness $\asymp\varepsilon\sqrt{m(Y)}/\rho$, and the directions of $x$ fill a fixed cone. Altogether the inner variables have volume at least $c\varepsilon m(Y)\ge c\varepsilon m(\beta)$. For given $y$ the vector $V\ell$ ranges over a disk of fixed radius, so $U_\perp$ ranges over an area $\asymp Y^{-2}$, and $V$ over a fixed interval. This cancels the factor $Y^2$ in $d^3y$, and $n=y/Y$ ranges over a fixed cone.
So $\vol(G_\varepsilon)\ge c\varepsilon(\beta-\alpha)m(\beta)$.
\end{proof}
\end{appendices}


\begin{thebibliography}{99}
\bibitem{DA} I. D'Ambrosio,
\textit{Knotted encounters and late returns in the Newtonian three-body problem}, preprint (2026),
\href{https://hexagonmath.org/abs/2612.04579v1}{Hexagon:2612.04579}.
\bibitem{FCZR} J. M. Fregeau, P. Cheung, S. F. Portegies Zwart and F. A. Rasio,
\textit{Stellar collisions during binary--binary and binary--single star interactions},
Mon. Not. R. Astron. Soc. \textbf{352} (2004), 1--19.
\href{https://arxiv.org/abs/astro-ph/0401004}{arXiv:astro-ph/0401004}.
\bibitem{GMH} K. G\"ultekin, M. C. Miller and D. P. Hamilton,
\textit{Three-body dynamics with gravitational wave emission},
Astrophys. J. \textbf{640} (2006), 156--166.
\href{https://arxiv.org/abs/astro-ph/0509885}{arXiv:astro-ph/0509885}.
\bibitem{HR} D. C. Heggie and F. A. Rasio,
\textit{The effect of encounters on the eccentricity of binaries in clusters},
Mon. Not. R. Astron. Soc. \textbf{282} (1996), 1064--1084.
\href{https://arxiv.org/abs/astro-ph/9506082}{arXiv:astro-ph/9506082}.
\bibitem{HI} P. Hut and S. Inagaki,
\textit{Globular cluster evolution with finite-size stars: cross sections and reaction rates},
Astrophys. J. \textbf{298} (1985), 502--520.
\bibitem{KD} B. Katz and S. Dong,
\textit{The rate of WD--WD head-on collisions may be as high as the SNe Ia rate}, preprint (2012),
\href{https://arxiv.org/abs/1211.4584}{arXiv:1211.4584}.
\bibitem{MH} S. L. W. McMillan and P. Hut,
\textit{Binary--single-star scattering. VI. Automatic determination of interaction cross sections},
Astrophys. J. \textbf{467} (1996), 348--358.
\href{https://arxiv.org/abs/astro-ph/9604015}{arXiv:astro-ph/9604015}.
\bibitem{SMR} J. Samsing, M. MacLeod and E. Ramirez-Ruiz,
\textit{Dissipative evolution of unequal-mass binary--single interactions and its relevance to gravitational-wave detections},
Astrophys. J. \textbf{853} (2018), 140.
\href{https://arxiv.org/abs/1706.03776}{arXiv:1706.03776}.
\bibitem{Sa} D. G. Saari,
\textit{Improbability of collisions in Newtonian gravitational systems},
Trans. Amer. Math. Soc. \textbf{162} (1971), 267--271. Erratum, \textbf{168} (1972), 521.
\bibitem{Sb} D. G. Saari,
\textit{Improbability of collisions in Newtonian gravitational systems. II},
Trans. Amer. Math. Soc. \textbf{181} (1973), 351--368.
\end{thebibliography}
\end{document}